\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,graphicx,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{heuristic}{Heuristic}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hyp}{\mathbb{H}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Rhat}{\widehat{\R}}
\newcommand{\dd}{\mathfrak d}
\newcommand{\area}{\operatorname{area}}
\newcommand{\vol}{\operatorname{vol}}

\title{Leopard spots, CM points, and class numbers}
\author{Danny Calegari}
\address{Department of Mathematics, University of Chicago, Chicago, Illinois, 60637}

\begin{document}

\begin{abstract}
Basmajian's identity writes the area of the totally geodesic boundary of a hyperbolic
manifold as a sum over its orthogeodesics. Behind it is a tiling of the boundary, up to
measure zero, by round disks, one for each orthogeodesic. We study this tiling in arithmetic
examples. Cut the Bianchi orbifold $\Hyp^3/\PSL(2,O_k)$ open along its totally geodesic modular
surface. We show that the disks are centred at CM points of the modular surface. More
generally, consider all orthogeodesics leaving one side of the surface and returning to it, now
allowed to cross it. For $n$ satisfying a congruence condition, the number of them with
$\cosh$-length $n$ is the Hurwitz class number $H(4(n^2-1)/|D_k|)$. Combined with the counting of common perpendiculars, this
gives, for $k\ne\Q(i)$,
\[ \textstyle\sum_{1<n\le Y}H\bigl(4(n^2-1)/|D_k|\bigr)\sim\frac{2\pi}{3}\,Y^2/\bigl(|D_k|^{3/2}L(2,\chi_{D_k})\bigr), \]
the sum running over the admissible $n$. This is a three-dimensional analogue of $\sum_{q\le Q}\varphi(q)\sim3Q^2/\pi^2$, which expresses
Euler's $\zeta(2)=\pi^2/6$. We also explain, heuristically, how Basmajian's identity for the modular orbifold,
opened up into an orbifold with geodesic boundary, already contains Euler's identity.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Basmajian's identity}
Let $M$ be a compact hyperbolic manifold whose boundary $S$ is totally geodesic. An
\emph{orthogeodesic} is a geodesic arc in $M$ that meets $S$ perpendicularly at both of its
endpoints. Basmajian \cite{Basmajian1993} proved that the volume of $S$ is a sum over the
orthogeodesics of $M$ of a function of their lengths alone. When $M$ is a surface, so that $S$
is a union of closed geodesics,
\begin{equation}\label{eq:basmajian2}
\operatorname{length}(S)=\sum_{\gamma}2\log\coth\frac{\ell(\gamma)}2 ,
\end{equation}
and when $M$ is a $3$-manifold,
\begin{equation}\label{eq:basmajian3}
\area(S)=\sum_{\gamma}\frac{4\pi}{e^{2\ell(\gamma)}-1}.
\end{equation}
Both sums run over orthogeodesics $\gamma$ with a chosen direction, so that each arc appears
twice, once leaving from each of its endpoints.

The proof is a picture \cite{Basmajian1993,Calegari2010}. Lift $M$ to the cover in which one
boundary component $\pi$ becomes a single plane. The other boundary components lift to
disjoint planes. Each of them casts a \emph{shadow} on $\pi$: the set of points of $\pi$ whose
perpendicular geodesic ray meets it. Thurston called these shadows \emph{leopard spots}; they arise in the definition of the skinning
map \cite{Calegari2010}. They
are round disks, they are disjoint, and they fill $\pi$ up to a set of measure zero, because
the limit set has measure zero. Each spot belongs to one orthogeodesic, and its size depends
only on the length $\ell$: its radius $r$ satisfies $\sinh r=1/\sinh\ell$. Summing the
areas of the spots gives \eqref{eq:basmajian2} and \eqref{eq:basmajian3}. Decomposing the unit
tangent sphere at each point of $M$ instead, according to the orthogeodesic that each geodesic
arc to the boundary is homotopic to, gives the volume identities of Bridgeman and Kahn
\cite{Bridgeman2011,BridgemanKahn2010,Calegari2010}. The
identities of McShane and Mirzakhani \cite{McShane1998,Mirzakhani2007} decompose a cusp or a
boundary geodesic in a similar spirit. There is a survey by Bridgeman and Tan
\cite{BridgemanTan2016}, and many relatives
\cite{Vlamis,BridgemanTanHitting,He2018,He2019,BasmajianParlierTan2020}.

\subsection{Arithmetic manifolds}
Arithmetic hyperbolic manifolds tend to contain many totally geodesic hypersurfaces. Their
orthospectra are arithmetic too: the numbers $\cosh\ell(\gamma)$ lie in a fixed number field,
often in $\tfrac12\Z$. (Doan and Le study surfaces whose orthospectrum is integral in this
sense \cite{DoanLe2025}.) So in an arithmetic manifold, Basmajian's identity should be an
identity of arithmetic. Its left side is a volume, which is usually a special value of a zeta
function. Its right side is a sum over orthogeodesics, and one may hope that the
orthogeodesics of a given length are counted by an arithmetic function.

This paper carries out that hope in the simplest family of examples, the \emph{Bianchi
orbifolds} $M_k=\Hyp^3/\PSL(2,O_k)$, where $O_k$ is the ring of integers of an imaginary
quadratic field $k$. Each $M_k$ contains a copy $F$ of the modular surface
$\Hyp^2/\PSL(2,\Z)$, as the image of the plane $\pi$ over the real axis (for $k=\Q(i)$, the image is
a quotient of the modular surface by an involution). We cut $M_k$ open
along $F$ and look at the leopard spots on $F$. Before that, we look at the modular surface
itself.

\subsection{The modular surface and Euler's identity}
The modular surface has a cusp rather than a geodesic boundary. But it is the limit of a family
of orbifolds $O_s$ with one geodesic boundary component, of length $L\to0$. In \S3 we write
Basmajian's identity for $O_s$ explicitly. Its terms are indexed by fractions $p/q$, and each
term is $L^2/q^2$ to leading order. So, as the cusp closes up, the identity turns into a
regularization of the divergent sum $\sum_{p/q}1/q^2$ of the diameters of Ford circles. The rate
of divergence is forced to be exactly $1/L$. Locating the cutoff in two ways, by counting
fractions and by following the geodesic flow, gives the same answer exactly when
$\zeta(2)=\pi^2/6$. This part of the paper is heuristic, and we support it numerically.

\subsection{Bianchi orbifolds: results}
The circles $g(\Rhat)$, for $g\in\PSL(2,O_k)$, form the \emph{Schmidt arrangement} of $k$
\cite{Schmidt,Stange2018Visualizing}. They are the circles at infinity of the lifts of $F$. For
$k\ne\Q(\sqrt{-3})$ no two of them cross, so $F$ is embedded in $M_k$
(Proposition~\ref{prop:embedded}). The leopard spots on $F$ are the disks bounded by the
outermost circles of the arrangement in the upper half-plane. For $k=\Q(i)$ they form the
Apollonian strip packing (Figure~\ref{fig:packings}).

For a circle $c$ of the arrangement in the upper half-plane, let $n(c)=\cosh\ell$, where $\ell$
is the distance between $\pi$ and the hemisphere over $c$. For a circle of centre $x+iy$ and
radius $r$, $n(c)=y/r$. Let $D$ be the discriminant of $k$, and let $H(N)$ denote the Hurwitz
class number: the number of $\SL(2,\Z)$-classes of positive definite binary quadratic forms of
discriminant $-N$, with the classes of multiples of $x^2+y^2$ and $x^2+xy+y^2$ counted with
weights $1/2$ and $1/3$.

\begin{theoremA}[Theorem~\ref{thm:classnumber}] Let $k$ be any imaginary quadratic field and
$n>1$. Count the circles $c$ of the Schmidt arrangement in the upper half-plane with
$n(c)=n$, up to the action of $\PSL(2,\Z)$, each with weight $1/|\mathrm{Stab}(c)|$. If $n$ is
admissible (that is, $2n\in\Z$, $4(n^2-1)/|D|\in\Z$, and a congruence condition holds;
Lemma~\ref{lem:adm}), the number is
\[ H\Bigl(\frac{4(n^2-1)}{|D|}\Bigr), \]
and otherwise it is $0$. For each such circle, the hyperbolic centre of its disk is the root
in $\Hyp^2$ of a positive definite form of discriminant $-4(n^2-1)/|D|$, and every such form
arises from exactly one circle.
\end{theoremA}

In other words, the leopard spots of the arrangement, and all the circles nested inside them,
are disks centred at CM points; the radius of a disk records the discriminant of the (not necessarily primitive) form attached
to it.
When $|D|$ is a prime or $8$, every $n\in\frac12\Z$ with $4(n^2-1)/|D|\in\Z$ is admissible; for
$k=\Q(i)$, the odd integers are. The remaining $n$ are not lost. They belong to other totally
geodesic surfaces $F_\xi$ in $M_k$, isometric to $F$. There are $2^{t-1}$ surfaces $F_\xi$,
including $F$, where $t$ is the number of primes dividing $D$: one for each genus of forms of
discriminant $D$. For $k=\Q(i)$ there are two (Theorem~\ref{thm:genus}).

Theorem~A counts all circles, nested or not. The asymptotic count of common perpendiculars,
due to Parkkonen and Paulin \cite{ParkkonenPaulin2017} (see also
\cite{DukeRudnickSarnak1993,EskinMcMullen1993,OhShah2013}), then gives:

\begin{theoremB}[Corollary~\ref{cor:euler}] For every imaginary quadratic field $k\ne\Q(i)$,
\[ \sum_{\substack{1<n\le Y\\ n\ \mathrm{admissible}}}H\Bigl(\frac{4(n^2-1)}{|D|}\Bigr)
\sim\frac{\area(F)^2}{4\pi\vol(M_k)}\,Y^2=\frac{2\pi}{3}\cdot\frac{Y^2}{|D|^{3/2}L(2,\chi_D)}, \]
and for $k=\Q(i)$, $\sum_{1<n\le Y,\,n\text{ odd}}H(n^2-1)\sim\pi Y^2/(24\,G)$, with $G$ Catalan's constant.
Here $n$ runs over $\frac12\Z$; it is an integer when $D$ is even.
\end{theoremB}

The value $L(2,\chi_D)$ has no known closed form. Euler's $\zeta(2)=\pi^2/6$ enters through
$\area(F)=\pi/3$, and the Dedekind zeta value $\zeta_k(2)=\zeta(2)L(2,\chi_D)$ through Humbert's
formula for the volume of $M_k$. In \S6 we explain this constant geometrically: around each point
of $F$ the circles of the arrangement are nested, and $\log n$ grows along the nest at the rate
$2\vol(M_k)/\area(F)$ on average. We conjecture that this rate holds at almost every point
(Conjecture~\ref{conj:levy}, Figure~\ref{fig:levy}). This is the three-dimensional analogue of
L\'evy's constant for continued fractions. Sullivan used the geometry of Bianchi orbifolds in the
same way, to study Diophantine approximation by imaginary quadratic numbers and the excursions of
geodesics into the cusps \cite{Sullivan1982}.

\subsection{Origin and credit}
This project grew out of some older unpublished ideas of mine about the arithmetic meaning of
Basmajian's identity, which I discussed with Yan Mary He; see also her paper \cite{He2018} on
Basmajian-type identities. The main arithmetic investigations reported here were carried out by
Claude, an AI model made by Anthropic, working in conversation with me. Claude worked out the
analysis of \S3, found and proved the results of \S\S4--6 (several of them in answer to my
questions), did all of the computer experiments, and made all of the figures. I, Danny Calegari,
consider Claude at minimum to be a full coauthor of this paper. Only the rules of the site on
which it is posted bar us from formalizing this in the author byline.

\section{Leopard spots}

We fix conventions for the picture behind Basmajian's identity, in the upper half-space model.
Points of $\Hyp^3$ are $(z,t)$ with $z\in\C$ and $t>0$. Planes are vertical half-planes and
hemispheres orthogonal to $\C$, so a plane is determined by its circle at infinity. Isometries
are the M\"obius maps $z\mapsto(az+b)/(cz+d)$ of $\C\cup\{\infty\}$, extended to $\Hyp^3$.

Let $\pi$ be the vertical plane over $\R$, and identify $\pi$ with the upper half-plane by
$(x,t)\mapsto x+it$. The geodesics perpendicular to $\pi$ are the quarter circles in the planes
$x=\text{const}$ that join $(x,0,t)\in\pi$ to the point $x+it$ of $\C$. In other words, they
rotate the upper half of $\C$ onto $\pi$, about the real axis. So the shadow on $\pi$ of the
hemisphere $P$ over a circle $c$ in the upper half-plane is \emph{the disk bounded by $c$
itself}, read in $\pi$ (Figure~\ref{fig:dictionary}). Its hyperbolic centre is the foot of the
common perpendicular from $\pi$ to $P$. Its hyperbolic radius $r$ satisfies $\sinh r=1/\sinh\ell$,
where $\ell$ is the length of that perpendicular, and
\begin{equation}\label{eq:n}
\cosh\ell=n(c)=\frac{\operatorname{Im}(\text{centre of }c)}{\text{radius of }c}.
\end{equation}
Its area is $2\pi(\cosh r-1)=2\pi\bigl(n/\sqrt{n^2-1}-1\bigr)=4\pi/(e^{2\ell}-1)$.

\begin{figure}[ht]
\centering\includegraphics[width=0.8\textwidth]{figures/dictionary.pdf}
\caption{The plane $\pi$ over the real axis, a circle $c$ in $\C$ and the hemisphere $P$ over it.
The geodesics perpendicular to $\pi$ (dashed) rotate $\C$ onto $\pi$, so the shadow of $P$ on $\pi$
is the disk of $c$ rotated into $\pi$. The dashed arcs from its boundary to $c$ sweep out the side
of the \emph{chimney} over the shadow. The bold arc is the common perpendicular, of length $\ell$
with $\cosh\ell=n$; its foot $p$ is the hyperbolic centre of the shadow.}
\label{fig:dictionary}
\end{figure}

If $M$ has finite volume and cusps, two boundary planes may be asymptotic, touching at a cusp.
Then the shadow is a horodisk, and its contribution to Basmajian's identity is the area of a
cusp neighbourhood of the boundary rather than a function of an orthogeodesic.

\section{The modular surface and Euler's identity}

This section is a warm-up in dimension two. It is heuristic, and supported by numerical
evidence. We open the cusp of the modular orbifold into a short geodesic and watch Basmajian's
identity as the geodesic shrinks back.

\subsection{Opening the cusp}
For $s>1$ let $G_s$ be the group generated by
\[ T(z)=sz,\qquad S(z)=\frac{z-x}{z-1},\qquad x=s-1+\frac1s . \]
Then $S^2=(ST)^3=1$. So $S$ is the rotation by $\pi$ about a point $p$, and $ST$ the rotation by
$2\pi/3$ about a point $q$. Let $b$ be the geodesic through $p$ and $q$, and $a$ and $c$ the
geodesics through $p$ and $q$ making angles $\pi/2$ and $\pi/3$ with $b$, chosen so that $S=r_ar_b$
and $ST=r_br_c$, where $r_x$ is the reflection in $x$. Then $T=r_ar_c$ is hyperbolic, so $a$ and $c$
do not meet, and $G_s$ is the orientation-preserving subgroup of the group generated by $r_a$,
$r_b$, $r_c$. The region bounded by $a$, $b$ and $c$ has angles $\pi/2$ and $\pi/3$, so by Poincar\'e's
polygon theorem (see \cite[\S9.8]{Beardon1983}) it is a fundamental domain for that reflection group,
which is therefore discrete. So $O_s=\Hyp^2/G_s$ is an orbifold with cone points of orders $2$ and $3$
and one geodesic boundary component, the image of the axis $(0,\infty)$ of $T$, of length
$L=\log s$. Its area is $\pi/3$. As $s\to1$, after conjugation in $\PSL(2,\R)$, it converges to the modular
orbifold $\Hyp^2/\PSL(2,\Z)$, with the boundary shrinking into the cusp.

The rule $z\mapsto z+1\ \leadsto T$, $z\mapsto-1/z\ \leadsto S$ identifies $G_s$ with
$\PSL(2,\Z)$ as an abstract group. Under it, the lifts of the boundary correspond to the
fractions $p/q$, just as the cusps of $\PSL(2,\Z)$ do. For $p/q\in[0,1)$ the lift is a semicircle
over an interval $[u,v]\subset[1,s]$, and these intervals are the leopard spots on the axis,
rotated onto $\R$ (Figure~\ref{fig:Ot}). Basmajian's identity \eqref{eq:basmajian2} becomes
\begin{equation}\label{eq:Ot}
\sum_{p/q\in[0,1)}\log\frac{v_{p/q}}{u_{p/q}}=\log s .
\end{equation}
The endpoints are rational functions of $s$, so \eqref{eq:Ot} is an infinite product
$\prod v/u=s$ of rational functions. At $s=2$, for example, the first factors come from
$[1,\tfrac32]$, $[\tfrac53,\tfrac95]$ and $[\tfrac{11}7,\tfrac{21}{13}]$, for $0/1$, $1/2$ and $1/3$.

\begin{figure}[ht]
\centering\includegraphics[width=0.8\textwidth]{figures/Ot_chimneys.pdf}
\caption{The orbifold $O_s$ at $s=2$. Top: one period $1\le|z|\le s$ of the cover in which the
boundary is the axis $(0,\infty)$, tiled by chimneys, one for each fraction $p/q\in[0,1)$. Bottom:
the boundary period in hyperbolic length, cut into its leopard spots.}
\label{fig:Ot}
\end{figure}

\subsection{Closing the cusp}
As $s\to1$, every term of \eqref{eq:Ot} tends to $0$ while their sum is $L$. In fact $G_{1/s}=G_s$, so the
identity for $-L$ is the identity for $L$, with the same terms, while the sum is $|L|$. So the
identity cannot be expanded term by term at $L=0$. The size of the terms is easy to find.

\begin{proposition}\label{prop:onen} For $p/q=1/m$, as $L\to0$ with $\lambda=mL$ fixed,
\[ \log\frac{v_{1/m}}{u_{1/m}}=\frac{L^2}{m^2}\Bigl(\frac{\lambda/2}{\sinh(\lambda/2)}\Bigr)^2\bigl(1+O(L^2)\bigr). \]
\end{proposition}

\begin{proof} The lift of $1/m$ is $ST^{-m}S(0,\infty)$, with endpoints $u=(x-E)/(1-E)$ and
$v=x(1-E)/(1-xE)$, where $E=s^{-m}=e^{-\lambda}$. Put $\delta=x-1=4\sinh^2(L/2)$. Expanding in
$\delta$, $\log(v/u)=\delta^2E/(1-E)^2+O(\delta^3)$, and $E/(1-E)^2=1/(4\sinh^2(\lambda/2))$.
\end{proof}

The factor $(\lambda/2)/\sinh(\lambda/2)$ suppresses a fraction once its partial quotient $m$
exceeds about $1/L$. Numerically, the same is true for every fraction. For
$p/q=[0;a_1,\dots,a_k]$, the term is $(L^2/q^2)\prod_iw(a_iL)$ to leading order, where
$w(\lambda)=((\lambda/2)/\sinh(\lambda/2))^2$. So \eqref{eq:Ot}, divided by $L^2$, reads
\begin{equation}\label{eq:renorm}
\sum_{p/q\in[0,1)}\frac1{q^2}\,W_{p/q}(L)=\frac1L,\qquad W_{p/q}(L)\to1\ \text{as}\ L\to0 .
\end{equation}
The numbers $1/q^2$ are the diameters of the Ford circles \cite{Ford1938}, and their sum
diverges. (Their three-dimensional analogues, the disjoint horoballs of a Bianchi group, are the
disjoint spheres that Sullivan used to study approximation of complex numbers by quotients of
integers of an imaginary quadratic field \cite{Sullivan1982}.) The deformation regularizes it, with divergence rate exactly $1/L$.

\subsection{Where Euler's identity appears}
Which fractions carry the mass in \eqref{eq:renorm}? Weight each $p/q$ by its share $\log(v/u)/L$
of the boundary. Two heuristics predict that, under this weighting, $\log q$ is approximately
exponentially distributed with mean $\pi^2/(6L)$.

\begin{heuristic}[counting] Since $\sum_q\varphi(q)q^{-s}=\zeta(s-1)/\zeta(s)$ has residue
$1/\zeta(2)$ at $s=2$, the shares $L/q^2$ add up to $(L/\zeta(2))\log Q$ over the fractions with
$q\le Q$. If the cutoff has the memoryless form $q^{-\kappa}$, then \eqref{eq:renorm} forces
$\zeta(1+\kappa)/\zeta(2+\kappa)\sim1/L$, that is $\kappa\sim L/\zeta(2)$. So the mean of $\log q$ is
$\zeta(2)/L$.
\end{heuristic}

\begin{heuristic}[dynamics] Continued fractions code the geodesic flow on the modular surface
\cite{Series1985}, and $\log q$ grows like half the flow time. By the factor $w$, a boundary point
is captured by the convergent just before the first excursion of its geodesic above height
about $1/L$ in the cusp. The geodesic flow enters that region at rate $L/(\pi A)$, where
$A=\pi/3$ is the area. So the mean of $\log q$ is $\pi A/(2L)=\pi^2/(6L)$. In symbolic language:
the factor $w(a_jL)$ removes a partial quotient $a_j$ with probability about
\[ \sum_a\frac{1-w(aL)}{a^2\log2}\approx\frac L{\log2}\int_0^\infty\frac{1-w(\lambda)}{\lambda^2}\,d\lambda=\frac L{2\log2}, \]
using the Gauss measure $\approx1/(a^2\log2)$ of large partial quotients and
$\int_0^\infty(\mu^{-2}-\sinh^{-2}\mu)\,d\mu=1$; and $\log q_j$ grows like $j\,\pi^2/(12\log2)$, by
L\'evy's theorem \cite{Levy1929,Khinchin}.
\end{heuristic}

The two heuristics agree exactly when $\zeta(2)=\frac\pi2\area(\Hyp^2/\PSL(2,\Z))=\pi^2/6$. In this
sense Basmajian's identity, read at the cusp, contains Euler's identity. A Monte Carlo test
samples boundary points of $O_s$ and finds the leopard spot containing each one exactly. With
4000 samples at each of $L=0.4,0.2,0.1,0.05,0.025$, the mean of $\log q$ fits $a/L+b+cL$ with
$a=1.600\pm0.024$ (prediction $\pi^2/6=1.645$, about two standard errors away). The mean
continued-fraction depth fits with $a=1.396\pm0.023$ (prediction $2\log2=1.386$). The distribution of $\log q$ approaches an
exponential law.

\begin{remark} The same reasoning suggests that the limit set of $G_s$ has Hausdorff dimension
$\delta_s$ with $1-\delta_s\sim3L/\pi^2$. This matches Hensley's asymptotic $1-\dim E_N\sim6/(\pi^2N)$ for continued
fractions with partial quotients at most $N$ \cite{Hensley1992} (see also \cite{McMullen1998}), with $N=2/L$.
\end{remark}

\section{The modular surface inside a Bianchi orbifold}

\subsection{Setup}
Let $k=\Q(\sqrt{-m})$, with $m>0$ squarefree, be an imaginary quadratic field. Let $D$ be its
discriminant ($D=-m$ if $m\equiv3\bmod4$, and $D=-4m$ otherwise), $O_k=\Z[\omega]$ its ring of
integers, where $\omega=\sqrt{-m}$ if $D=-4m$ and $\omega=(1+\sqrt{-m})/2$ if $D=-m$ (so
$\operatorname{Im}\omega=\sqrt{|D|}/2$), and $\dd=\sqrt D\,O_k$. The group $\Gamma=\PSL(2,O_k)$ acts on $\Hyp^3$ with quotient the
Bianchi orbifold $M_k$, of finite volume
\[ \vol(M_k)=\frac{|D|^{3/2}}{4\pi^2}\zeta_k(2)=\frac{|D|^{3/2}}{24}L(2,\chi_D) \]
by Humbert's formula \cite{Humbert1919}; a gap in Humbert's proof was filled by Grunewald and
K\"uhnlein \cite{GrunewaldKuhnlein1998}, and the formula is stated, for example, in
\cite[\S2]{Sengun2014} (see also \cite{EGM1998,MaclachlanReid2003}). The stabilizer of the plane
$\pi$ over $\R$ is $\PSL(2,\Z)$, except that for $k=\Q(i)$ it also contains $z\mapsto-z$, which
exchanges the two sides of $\pi$. (An element of $\Gamma$ preserving $\Rhat$ is $\lambda A$ with $A$
real. If $\det A<0$ then $\lambda$ is imaginary, so the entries of $\lambda A$ lie in $\sqrt{-m}\,\Z$, and
its determinant lies in $m\Z$; this is possible only for $m=1$.) So the image of $\pi$ is a totally
geodesic surface $F$: a two-sided copy of the modular surface, of area $\pi/3$, if $k\ne\Q(i)$, and
a one-sided surface of area $\pi/6$, covered twice by the modular surface, if $k=\Q(i)$. Totally geodesic surfaces in Bianchi orbifolds are classified by binary
Hermitian forms \cite{MaclachlanReid1991,JamesMaclachlan1996,MaclachlanReid2003}.

The lifts of $F$ are the planes over the circles $g(\Rhat)$, $g\in\Gamma$. This is the Schmidt
arrangement $\mathcal S_k$, studied by A.~L.~Schmidt in connection with continued fractions
over $k$ \cite{Schmidt} and by Stange \cite{Stange2018Visualizing,Stange2018Apollonian}. Stange
showed that the circles of $\mathcal S_k$ correspond to ideal classes in orders of $k$, the
conductor of the order being a fixed multiple of the curvature of the circle, so that they can
be counted by class numbers \cite{Stange2018Visualizing}. That count is by curvature, a distance from the point $\infty$. Below
we count instead by distance from the circle $\Rhat$, and other class numbers appear.

\subsection{Circles as Hermitian matrices}
A circle in $\C\cup\{\infty\}$ is the zero set of $A|z|^2+2\operatorname{Re}(\bar Bz)+C$, for a Hermitian matrix
$H=\bigl(\begin{smallmatrix}A&B\\\bar B&C\end{smallmatrix}\bigr)$ with $\det H<0$, which we
normalize by $\det H=-1$. If $H$ is the matrix of a circle, then $g^*Hg$ is the matrix of its image
under $g^{-1}$. The real line has
$H_{\Rhat}=\bigl(\begin{smallmatrix}0&i\\-i&0\end{smallmatrix}\bigr)$. For a circle in the upper
half-plane, with $A>0$, the quantity $n$ of \eqref{eq:n} is $-\operatorname{Im}B$. For
$g=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\SL(2,O_k)$, a direct computation
gives
\begin{equation}\label{eq:orbit}
g^*H_{\Rhat}g=\begin{pmatrix}\sqrt{|D|}\,\alpha&iX\\-i\bar X&\sqrt{|D|}\,\gamma\end{pmatrix},
\qquad X=\bar ad-\bar cb,\quad \alpha,\gamma\in\Z .
\end{equation}
Since $ad-bc=1$ and $x\equiv\bar x\bmod\dd$ for $x\in O_k$, we also have $X\equiv1\bmod\dd$. Taking
real parts, $\operatorname{Re}X\equiv1\bmod 2m$ when $D=-4m$, and $2\operatorname{Re}X$ is an integer $\equiv2\bmod m$ when $D=-m$.
For a circle with matrix \eqref{eq:orbit}, $|\operatorname{Re}X|$ is its inversive product with $\Rhat$: the
cosine of the angle of intersection if the two circles cross, and $\cosh$ of the distance between
the two planes if they do not. Two circles cross exactly when the inversive product is less
than~$1$.

\begin{proposition}\label{prop:embedded} If $k\ne\Q(\sqrt{-3})$, no two circles of $\mathcal S_k$
cross. So $F$ is an embedded totally geodesic surface in $M_k$.
\end{proposition}

\begin{proof} The group $\Gamma$ acts transitively on $\mathcal S_k$ and preserves inversive products,
so it suffices to show that no circle of $\mathcal S_k$ crosses $\Rhat$. When $D=-4m$, $\operatorname{Re}X$ is an
integer $\equiv1\bmod2m$, so it is not $0$. When $D=-m$, $2\operatorname{Re}X$ is an integer $\equiv2\bmod m$; it can
lie in $\{-1,0,1\}$ only if $m\mid3$. So $|\operatorname{Re}X|\ge1$ unless $m=3$. \end{proof}

\subsection{The leopard spots}
In this subsection $k\ne\Q(\sqrt{-3})$, so that $F$ is embedded. Cut $M_k$ open along $F$. The other boundary planes facing the upper side of $\pi$ are the
planes over the \emph{outermost} circles of $\mathcal S_k$ in the upper half-plane, those not
contained in any other. By \S2 their leopard spots are the disks they bound, read in $\pi$. These
fill $\pi$ up to measure zero, as in \S1.1. Indeed, let $R$ be the region between $\pi$ and the planes
over the outermost circles, and $\Gamma'$ its stabilizer in $\Gamma$, so that $R/\Gamma'$ is the cut-open
orbifold, of finite volume. The limit set $\Lambda'$ of $\Gamma'$ contains $\Rhat$ and every outermost
circle, since the stabilizer in $\Gamma'$ of each of these is a lattice in the isometries of its plane.
A point $\zeta$ of the upper half-plane outside every closed outermost disk lies in $\Lambda'$ too.
Otherwise a small round disk $D\ni\zeta$ would miss $\Lambda'$, hence miss every outermost circle and
lie outside every outermost disk. The half-space over $D$ would then lie in $R$, and, after
shrinking $D$, meet only finitely many of its translates by $\Gamma'$, so $R/\Gamma'$ would have infinite
volume. Finally, the convex hull of $\Lambda'$ lies in $R$. The faces of $R$ fall into finitely many
$\Gamma'$-orbits, whose quotients make up the boundary of the cut-open orbifold, copies of $F$ of finite
area; so the $\varepsilon$-collars beyond them have finite volume modulo $\Gamma'$, and every bounded
neighbourhood of the convex core of $\Gamma'$ has finite volume; since the orders of the finite subgroups of $\Gamma'$ are
bounded, $\Gamma'$ is geometrically finite, in each of the equivalent senses of \cite{Bowditch1993}. By Ahlfors's theorem \cite{Ahlfors1966}, $\Lambda'$, which misses the lower
half-plane, has measure zero. The
spots tangent to $\R$ are horodisks: the orbit of the half-plane above the line
$\operatorname{Im}z=\operatorname{Im}\omega$. (A circle of $\mathcal S_k$ tangent to $\Rhat$ has $n=1$, so the form $q_H$, defined as in
Lemma~\ref{lem:forms}, has discriminant $0$, and the point of tangency $u/2\alpha$ is rational. Moving it to
$\infty$ by $\PSL(2,\Z)$ turns the circle into a line of $\mathcal S_k$ parallel to $\R$, that is, one
of the lines $\operatorname{Im}z=j\operatorname{Im}\omega$, $j\in\Z$, by the end of the proof of
Theorem~\ref{thm:transitive}. Only $j=1$ gives an outermost circle.) This orbit contributes area $1/\operatorname{Im}\omega=2/\sqrt{|D|}$ to the upper side
of $F$, whose area is $\pi/3$. Basmajian's identity therefore reads:

\begin{proposition}\label{prop:basmajian} For $k\ne\Q(\sqrt{-3})$,
\[ \sum_{c}\frac1{|\mathrm{Stab}(c)|}\cdot\frac1{e^{2\ell(c)}-1}=\frac1{12}-\frac1{2\pi\sqrt{|D|}}, \]
where $c$ runs over the outermost circles of $\mathcal S_k$ in the upper half-plane, not tangent
to $\R$, up to the action of $\PSL(2,\Z)$, and $\cosh\ell(c)=n(c)$.
\end{proposition}

The term $\tfrac1{12}=-\chi(\PSL(2,\Z))/2$ is the cusp-free value \cite{Calegari2010}; the second
term is the cusp correction. Numerically, summing the spots of radius at least $1/640$ and
extrapolating gives the right side to within $0.2$--$1\%$ for $k=\Q(i),\Q(\sqrt{-2}),\Q(\sqrt{-7})$
and $\Q(\sqrt{-11})$.

For $k=\Q(i)$ the outermost circles form the Apollonian strip packing
\cite{GLMWY2003,GLMWY2005,KontorovichOh2011,Stange2018Apollonian}. For other $k$ they form other
circle packings of the same kind \cite{Stange2018Apollonian,KontorovichNakamura2019,FuchsStangeZhang2019}. In every case
the group of the packing has infinite index in $\Gamma$, and so the sum in
Proposition~\ref{prop:basmajian} is over a sparse subset of the circles. The arithmetic appears when we
count all the circles of $\mathcal S_k$, nested ones included.

\begin{figure}[p]
\centering
\includegraphics[width=0.74\textwidth]{figures/packing_Qi.pdf}\\[2ex]
\includegraphics[width=0.74\textwidth]{figures/packing_Qsqrt2.pdf}\\[2ex]
\includegraphics[width=0.74\textwidth]{figures/packing_Qsqrt7.pdf}
\caption{Leopard spots on the modular surface $F\subset M_k$, for $k=\Q(i)$, $\Q(\sqrt{-2})$ and
$\Q(\sqrt{-7})$ (top to bottom). Left: the upper half-plane, with the standard fundamental
domain of $\PSL(2,\Z)$ dashed. Right: the same packing in the Poincar\'e disk, centred at
$\rho=e^{i\pi/3}$. Grey: the horodisk $\operatorname{Im}z>\operatorname{Im}\omega$ and its images. Other spots are
coloured by $n=\cosh\ell$. The largest are $n=7$ at $\rho$ (weight $1/3$) for $\Q(i)$; $n=3$ at $i$ and
$n=5$ at $\rho$ for $\Q(\sqrt{-2})$; and $n=5/2$ at $\rho$ for $\Q(\sqrt{-7})$.}
\label{fig:packings}
\end{figure}

\section{The orthospectrum is arithmetic}

\subsection{From circles to quadratic forms}
Every circle of $\mathcal S_k$ in the upper half-plane is recorded by two numbers: how far it
is from $\R$, and where its shadow is centred. The next lemma shows that both are arithmetic.

\begin{lemma}\label{lem:forms} Let $H$ be as in \eqref{eq:orbit}, with $\alpha>0$, and write
$X=-n+\frac{\sqrt D}2u$ with $u\in\Z$. Suppose $n>1$, that is, the circle lies in the upper
half-plane and does not touch $\R$. Put $q_H(x,y)=\alpha x^2-uxy+\gamma y^2$ and
$N=4(n^2-1)/|D|$. Then $q_H$ is a positive definite integral form of discriminant $-N$. Its root
$(u+i\sqrt N)/2\alpha$ in $\Hyp^2$ is the hyperbolic centre of the shadow of the circle of $H$, and
$n$ is $\cosh$ of the length of the perpendicular. The circle is determined by $(n,q_H)$, and
$h\in\SL(2,\Z)$ acts by $q\mapsto q\circ h$, fixing $n$.
\end{lemma}

\begin{proof} Write $\operatorname{Nm}$ for the norm from $k$ to $\Q$. Then $\det H=-1$ says $\operatorname{Nm}(X)=|D|\alpha\gamma+1$, that is $n^2+\frac{|D|}4u^2=|D|\alpha\gamma+1$,
which is $u^2-4\alpha\gamma=-N$. The real part of $H$ is $\sqrt{|D|}$ times the matrix of $q_H$,
and its imaginary part is $-n$ times that of $H_{\Rhat}$, which $\SL(2,\Z)$ preserves. The centre of
the circle is $-iX/\sqrt{|D|}\alpha$ and its radius is $1/\sqrt{|D|}\alpha$, so the hyperbolic centre
of its disk is $\frac u{2\alpha}+i\frac{\sqrt{n^2-1}}{\sqrt{|D|}\alpha}$, the root of $q_H$. \end{proof}

So the disk of every circle of $\mathcal S_k$ is centred at a CM point, a point of $\Hyp^2$ that
satisfies a quadratic equation over $\Q$. Its CM field is $\Q(\sqrt{D(n^2-1)})$. Moreover
$e^\ell=\bigl(\nu+\sqrt{\nu^2-4}\bigr)/2$ with $\nu=2n\in\Z$, a unit of norm $1$. Compare Sarnak's
count of the closed geodesics of the modular surface: those of trace $\nu$ are counted by class
numbers of discriminant $\nu^2-4$ \cite{Sarnak1982}. Here the orthogeodesics of $\cosh$-length
$\nu/2$ will be counted by class numbers of discriminant $-(\nu^2-4)/|D|$.

\subsection{Which forms occur}
Not every $(n,q)$ need come from a circle of $\mathcal S_k$. Let $\Lambda$ be the set of matrices of the
shape \eqref{eq:orbit}, with $X\in O_k$, $\det H=-1$ and $X\equiv\pm1\bmod\dd$. By the computation
above, the matrices of the circles of $\mathcal S_k$ lie in $\Lambda$. Moreover $\Lambda$ is preserved
by $\SL(2,O_k)$. Indeed, let $H\in\Lambda$ and
$g=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\SL(2,O_k)$. The diagonal entries of $g^*Hg$
are $\sqrt{|D|}(\alpha|a|^2+\gamma|c|^2)-2\operatorname{Im}(X\bar ac)$ and the same with $b,d$; they lie in
$\sqrt{|D|}\,\Z$ because $2\operatorname{Im}w\in\sqrt{|D|}\,\Z$ for $w\in O_k$. The off-diagonal entry is $iX'$ with
\[ X'=X\bar ad-\bar X\bar cb-\sqrt D(\alpha\bar ab+\gamma\bar cd)\in O_k, \]
and $X'\equiv X(\bar ad-\bar cb)\equiv X\bmod\dd$, since $\bar X\equiv X$ and $\bar ad-\bar cb\equiv ad-bc=1$.

\begin{lemma}\label{lem:adm} Given $n>1$ with $2n\in\Z$, with $N=4(n^2-1)/|D|$ a positive integer,
and a form $q$ of discriminant $-N$, the number $X=-n+\frac{\sqrt D}2u$ lies in $O_k$, and its class modulo $\dd$
depends only on $n$. Call $n$ \emph{admissible} if this class is $\pm1$. Explicitly, $n$ is
admissible iff $N\equiv0\bmod4$ and $n\equiv\pm1\bmod2m$ (when $D=-4m$), or $2n\equiv\pm2\bmod m$
(when $D=-m$). If $|D|$ is a prime, or $8$, every such $n$ is admissible; if $D=-4$, the odd ones.
\end{lemma}

\begin{proof} If $D=-4m$, then $n\in\Z$: if $2n$ were odd, $4(n^2-1)=(2n)^2-4$ would be odd and
$N$ not an integer. So $X=-n+u\sqrt{-m}$ and $O_k/\dd$ records $(-n\bmod2m,\,u\bmod2)$, with
$u\equiv N\bmod2$ because $u^2\equiv-N\bmod4$. If $D=-m$, then $X=(-2n+u\sqrt{-m})/2$, and $2n\equiv u\bmod2$
holds automatically because $u^2\equiv-N\bmod4$ and $mN=(2n)^2-4$; the map $(r+s\sqrt{-m})/2\mapsto r/2$ identifies
$O_k/\dd$ with $\Z/m$ and sends $X$ to $-n$. For $|D|$ prime, $N\in\Z$ gives $(2n)^2\equiv4$, hence
$2n\equiv\pm2$. For $D=-8$ or $-4$, $N\in\Z$ (resp.\ $N\equiv0\bmod4$) forces $n$ odd, and then
$n^2-1\equiv0\bmod8$ and $n\equiv\pm1\bmod2m$. \end{proof}

The heart of the matter is to show that every matrix in $\Lambda$ comes from a circle of $\mathcal S_k$.
Every circle in $\Lambda$ passes through points of $k$. The key point is that it passes through a
point that $\Gamma$ can move to $\infty$, \emph{whatever the class number of $k$}.

\begin{lemma}\label{lem:principal} Let $H\in\Lambda$ with $\alpha\ne0$, choose $\varepsilon=\pm1$
with $X\equiv\varepsilon\bmod\dd$, and put $a_0=(X-\varepsilon)/\sqrt D\in O_k$. Then $z^*=a_0/\alpha$
lies on the circle of $H$, and the ideal $(a_0,\alpha)$ of $O_k$ is generated by a rational integer.
\end{lemma}

\begin{proof} That $z^*$ lies on the circle is a one-line computation using
$\operatorname{Nm}(X)=|D|\alpha\gamma+1$. Let $F_H=H/\sqrt{|D|}$ and $v=(a_0,\alpha)^T$. A direct computation gives
$v^*F_He_1=\varepsilon\alpha/\sqrt D$ and $v^*F_He_2=-\varepsilon a_0/\sqrt D$, so
$v^*F_H\,O_k^2=\dd^{-1}(a_0,\alpha)$. On the other hand $\sqrt D\,F_H$ has entries in $O_k$ and
determinant $1$, so $F_HO_k^2=\dd^{-1}O_k^2$ and $v^*F_H\,O_k^2=\dd^{-1}(\bar a_0,\alpha)$. Hence the ideal
$\mathfrak a=(a_0,\alpha)$ equals its conjugate. So it is a rational ideal times a product of
distinct ramified primes. It remains to see that no ramified prime $\mathfrak p$ occurs to an odd
power. Put $\kappa=2(1+\varepsilon n)/|D|$. Then $a_0=(u+\varepsilon\kappa\sqrt D)/2$, $\operatorname{Nm}(a_0)=\alpha\gamma+\kappa$
(so $\kappa\in\Z$), and $4\alpha\gamma-u^2=\kappa(\kappa|D|-4)$. For odd $p$ the valuation of $a_0$ at
$\mathfrak p$ is $\min(2v_p(u),2v_p(\kappa)+1)$. If it were odd and at most $2v_p(\alpha)$, then
$v_p(\kappa)<v_p(u),v_p(\alpha)$. That would give $v_p(4\alpha\gamma-u^2)>v_p(\kappa)=v_p(\kappa(\kappa|D|-4))$, a
contradiction. At the prime above $2$, when $D=-4m$, write $u=2u'$, so that $a_0=u'+\varepsilon\kappa\sqrt{-m}$
and $\alpha\gamma-u'^2=\kappa(m\kappa-1)$. If $m$ is even, the same argument applies. If $m$ is odd, then
$m\equiv1\bmod4$, so $x+y\sqrt{-m}$ has odd norm if exactly one of the integers $x,y$ is odd, and
norm $\equiv2\bmod4$ if both are. Hence the valuation of $a_0$ is odd exactly when $u'$ and $\kappa$
have the same $2$-adic valuation $j$, and it is then $2j+1$. If also $2^{j+1}\mid\alpha$, then $\alpha\gamma-u'^2$ is odd while
$\kappa(m\kappa-1)$ is even (if $j=0$), or $v_2(\alpha\gamma-u'^2)>j=v_2(\kappa(m\kappa-1))$ (if $j\ge1$).
Either way we have a contradiction. \end{proof}

\begin{theorem}\label{thm:transitive} For every imaginary quadratic field $k$, the matrices in
$\Lambda$ are exactly the matrices $\pm g^*H_{\Rhat}g$, $g\in\SL(2,O_k)$.
\end{theorem}

\begin{proof} Let $H\in\Lambda$. If $\alpha\ne0$, then by Lemma~\ref{lem:principal}, $z^*=a/c$ with $a,c\in O_k$
generating $O_k$. Complete $\bigl(\begin{smallmatrix}a&\ast\\c&\ast\end{smallmatrix}\bigr)\in\SL(2,O_k)$.
This moves $z^*$ to $\infty$, and $\Lambda$ is preserved, so we may assume that $\alpha=0$, that is, the
circle of $H$ is a line. Then $\operatorname{Nm}(X)=1$, so $X$ is a unit $\equiv\pm1\bmod\dd$. Hence $X=\pm1$:
for $k=\Q(i)$ the units $\pm i$ are not $\equiv\pm1$ modulo $\dd=(2)$. (For $k=\Q(\sqrt{-3})$, first apply a rotation $z\mapsto\zeta z$,
$\zeta^3=1$, which multiplies $X$ by a cube root of unity, and change the sign of $H$ if needed.) Now $H=\pm\bigl(\begin{smallmatrix}0&i\\-i&\sqrt{|D|}\gamma\end{smallmatrix}\bigr)$, which is the
translate of $H_{\Rhat}$ by $z\mapsto z-\gamma\omega$. \end{proof}

\begin{theorem}\label{thm:classnumber} Theorem~A holds.
\end{theorem}

\begin{proof} By Theorem~\ref{thm:transitive} the circles of $\mathcal S_k$ are those of $\Lambda$. By
Lemma~\ref{lem:forms} they inject into pairs $(n,q)$, equivariantly. By Lemma~\ref{lem:adm} every
form occurs when $n$ is admissible, and none occurs when it is not. An element of $\PSL(2,\Z)$
fixes a circle iff it fixes its form, so the stabilizers have orders $2$, $3$ or $1$ exactly as in
the definition of $H(N)$. \end{proof}

Figure~\ref{fig:mult} shows Theorem~A at work. Geometrically, Theorem~A counts the
orthogeodesics of $M_k$ that leave $F$ from the upper side of $\pi$ and return to $F$, now allowed
to cross $F$ in their interior. Those
that do not cross $F$ give the leopard spots of \S4.

\begin{figure}[p]
\centering
\includegraphics[width=0.64\textwidth]{figures/mult_Qi.pdf}\\[2ex]
\includegraphics[width=0.8\textwidth]{figures/mult_Qsqrt7.pdf}
\caption{Theorem~A for $k=\Q(i)$ (top, $N=n^2-1$) and $k=\Q(\sqrt{-7})$ (bottom, $N=(4n^2-4)/7$).
Each panel shows all circles with one value of $n$, as hyperbolic disks of radius
$\operatorname{arcsinh}(1/\sqrt{n^2-1})$ about CM points. The disks centred in the fundamental domain are
labelled by their reduced forms $(a,b,c)$, and their weighted number is $H(N)$. For $n=7$ and
$k=\Q(i)$: $H(48)=10/3$, from $(1,0,12)$, $(2,0,6)$, $(3,0,4)$ and $(4,4,4)$ with weight $1/3$. Filled
disks are leopard spots; outlined ones are nested inside larger circles, often inside the cusp
horodisk (grey). Faint background: the leopard-spot packing.}
\label{fig:mult}
\end{figure}

\subsection{The other genera}
When $n$ is not admissible, the forms of discriminant $-N$ still define circles. Their matrices
lie in the larger set $\Lambda_{\rm tot}$ of matrices \eqref{eq:orbit} with $X\in O_k$ and
$\det H=-1$, but have $X\equiv\xi\bmod\dd$ with $\xi^2=1$ and $\xi\ne\pm1$. These circles are the
lifts of other totally geodesic surfaces, isometric to $F$.

\begin{proposition}\label{prop:normalizer} Let $\mathfrak a$ be a product of distinct ramified
primes, and let $\alpha_{\mathfrak a}$ be the product of the rational primes below them, so that
$\mathfrak a^2=(\alpha_{\mathfrak a})$ with $\alpha_{\mathfrak a}$ a positive integer. Choose $M\in M_2(\mathfrak a)$ with
$\det M=\alpha_{\mathfrak a}$. Then $\sigma=M/\sqrt{\alpha_{\mathfrak a}}$ normalizes $\SL(2,O_k)$ and preserves
$\Lambda_{\rm tot}$. It multiplies the class of $X$ by a square root $\xi_{\mathfrak a}$ of $1$
modulo $\dd$. The local component of $\xi_{\mathfrak a}$ at a ramified prime is nontrivial (it is $-1$ at
odd primes) exactly when the prime divides $\mathfrak a$.
\end{proposition}

\begin{proof} If $e,f$ generate $\mathfrak a$, then $e\mathfrak a+f\mathfrak a=\mathfrak a^2\ni\alpha_{\mathfrak a}$, so
$eh_2-fh_1=\alpha_{\mathfrak a}$ for some $h_1,h_2\in\mathfrak a$, and
$M=\bigl(\begin{smallmatrix}e&f\\h_1&h_2\end{smallmatrix}\bigr)$ will do. For $g\in\SL(2,O_k)$, $\sigma g\sigma^{-1}=Mg\operatorname{adj}(M)/\alpha_{\mathfrak a}$ has entries in
$\mathfrak a^2/\alpha_{\mathfrak a}=O_k$, and the same holds for $\sigma^{-1}$. Write
$\operatorname{adj}M=\bigl(\begin{smallmatrix}a'&b'\\c'&d'\end{smallmatrix}\bigr)$, with entries in $\mathfrak a$. The
matrix of $\sigma$ applied to the circle of $H\in\Lambda_{\rm tot}$ is
$H'=\operatorname{adj}(M)^*H\operatorname{adj}(M)/\alpha_{\mathfrak a}$, of determinant $-1$. Its diagonal entries have
the form $(\sqrt{|D|}\,\alpha|x|^2+\sqrt{|D|}\,\gamma|y|^2+2\operatorname{Re}(iX\bar xy))/\alpha_{\mathfrak a}$ with
$x,y\in\mathfrak a$; since $|x|^2,|y|^2\in\alpha_{\mathfrak a}\Z$ and $\bar xy\in\alpha_{\mathfrak a}O_k$, they lie
in $\sqrt{|D|}\,\Z$. Its off-diagonal entry is $iX'$ with
\[ X'=\bigl(X\bar a'd'-\bar X\bar c'b'-\sqrt D(\alpha\bar a'b'+\gamma\bar c'd')\bigr)/\alpha_{\mathfrak a}\in O_k . \]
So $H'\in\Lambda_{\rm tot}$. Since $\bar c'b'/\alpha_{\mathfrak a}\in O_k$ and $\bar X\equiv X\bmod\dd$, we get
$X'\equiv X\xi_{\mathfrak a}\bmod\dd$ with $\xi_{\mathfrak a}=(\bar a'd'-\bar c'b')/\alpha_{\mathfrak a}$.
At a ramified prime $\mathfrak p\mid\mathfrak a$ with uniformizer $\pi_{\mathfrak p}$, this is congruent to
$\bar\pi_{\mathfrak p}/\pi_{\mathfrak p}$, which is $-1$ for odd $p$ (take $\pi_{\mathfrak p}=\sqrt{-m}$) and the
non-trivial square root of $1$ at $2$. At $\mathfrak p\nmid\mathfrak a$, $\alpha_{\mathfrak a}$ is a unit at
$\mathfrak p$ and $\bar x\equiv x$ modulo the $\mathfrak p$-part of $\dd$, so $\xi_{\mathfrak a}\equiv\det(\operatorname{adj}M)/\alpha_{\mathfrak a}=1$. \end{proof}

\begin{theorem}\label{thm:genus} Let $t$ be the number of primes dividing $D$, and $R$ the set of
square roots of $1$ in $(O_k/\dd)^\times$ modulo $\pm1$; it has $2^{t-1}$ elements, the number of
genera of forms of discriminant $D$ (and $2$ elements if $D=-4$). For each $\xi\in R$ the matrices
with $X\equiv\xi$ are the lifts of one totally geodesic surface $F_\xi=\sigma(F)$, isometric to $F$.
For every $n>1$ with $2n\in\Z$ and $N=4(n^2-1)/|D|\in\Z$, the forms of discriminant $-N$ (whose weighted number is $H(N)$) correspond to
the common perpendiculars, of length $\operatorname{arccosh}n$, leaving $\pi$ on its upper side, from $F$ to the surface
$F_\xi$, where $\xi$ is the class of $n$.
\end{theorem}

\begin{proof} Choose $\mathfrak a$ with $\xi_{\mathfrak a}=\xi$, by Proposition~\ref{prop:normalizer}; the local
components show that every $\xi$ occurs. Then $\sigma$ carries $\Lambda=\Gamma\cdot H_{\Rhat}$ into
the class $\xi$ part of $\Lambda_{\rm tot}$, and $\sigma^{-1}$, which is of the same kind, carries
it back since $\xi^2=1$, and since it normalizes $\Gamma$ it induces an isometry of
$M_k$ carrying $F$ to $F_\xi$. The rest is Lemma~\ref{lem:forms}. \end{proof}

When $\mathfrak a$ is not principal, $F_\xi$ runs out into a cusp of $M_k$ of class $[\mathfrak a]$.
For $k=\Q(\sqrt{-5})$, the even $n$ belong to the surface through the cusp at $(1+\sqrt{-5})/2$.

\section{Counting, and Euler's identity in dimension three}

\subsection{The count}
In dimension two, the fractions $p/q$ index the common perpendiculars from a cusp neighbourhood
of the modular surface to itself. Their count $\sum_{q\le Q}\varphi(q)\sim3Q^2/\pi^2$ is Euler's
$\zeta(2)=\pi^2/6$ in disguise, and it is a special case of a general theorem: the number of
common perpendiculars of length at most $t$ between two finite-volume totally geodesic or
horospherical submanifolds of a hyperbolic $d$-manifold is asymptotic to an explicit constant
times $e^{(d-1)t}$
\cite{ParkkonenPaulin2017,ParkkonenPaulinSurvey,BAPP2019}. Applying the same theorem to $F\subset M_k$,
and counting the common perpendiculars by Theorem~A, gives the three-dimensional analogue.

\begin{corollary}\label{cor:euler} For every imaginary quadratic field $k$ and every $\xi\in R$, with $n$
running over $\frac12\Z$,
\[ \sum_{\substack{1<n\le Y\\ n\text{ of class }\xi}}H\Bigl(\frac{4(n^2-1)}{|D|}\Bigr)\sim c_kY^2,\qquad
c_k=\frac{\area(F)\,\area(F^+)}{4\pi\vol(M_k)} . \]
Here $F^+$ is the upper side of $F$, of area $\pi/3$. So $c_k=2\pi/(3|D|^{3/2}L(2,\chi_D))$ when
$k\ne\Q(i)$, where $F$ is two-sided of area $\pi/3$, and $c_{\Q(i)}=\pi/(24G)$, where $F$ is
one-sided of area $\pi/6$.
In particular the sum over all $n\in\frac12\Z$ with $4(n^2-1)/|D|\in\Z$ is $\sim|R|\,c_kY^2$.
\end{corollary}

\begin{proof} By Theorems~\ref{thm:classnumber} and~\ref{thm:genus}, the sum counts the common
perpendiculars from $F^+$ to $F_\xi$ with $\cosh$-length at most $Y$, with orbifold weights.
Parkkonen and Paulin \cite[Cor.~21]{ParkkonenPaulin2017} (we use the numbering of the arXiv
version, arXiv:1305.1332v4) show that the number of common
perpendiculars of length at most $t$ between finite-volume totally geodesic suborbifolds $A^-$
and $A^+$ of a hyperbolic $3$-orbifold $M$ is asymptotic to
\[ \frac{\area(A^-)\area(A^+)}{8\pi\vol(M)}\,e^{2t} \]
when no nontrivial element of the group fixes $A^\pm$ pointwise, as is the case here. Their count
runs over the lifts of $A^+$ disjoint from a fixed lift $\pi$ of $A^-$, modulo the stabilizer of
$\pi$, with orbifold weights; so here it counts the circles of class $\xi$ in both half-planes.
Here $e^{2t}\sim4Y^2$. For $k\ne\Q(i)$, $F$ is two-sided with $\area(F)=\pi/3$, the stabilizer of $\pi$
is $\PSL(2,\Z)$ (\S4.1), and $z\mapsto\bar z$ matches the circles in the two half-planes, so their
count is twice ours. For $k=\Q(i)$, $F$ is one-sided, of area $\pi/6$, and the stabilizer of $\pi$
exchanges the two half-planes, so their count is ours. Finally
$\vol(M_k)=|D|^{3/2}L(2,\chi_D)/24$. \end{proof}

Numerically, the ratio of the sum to $c_kY^2$ is $1.000$ at $Y=801$ for $\Q(\sqrt{-2})$, and
within about $3\%$ for $\Q(i)$, $\Q(\sqrt{-3})$, $\Q(\sqrt{-5})$, $\Q(\sqrt{-7})$ and $\Q(\sqrt{-15})$ at
$Y\approx400$--$800$, class by class. The ratio oscillates by a few percent rather than converging
monotonically. Parkkonen and Paulin also give a power-saving error term in the arithmetic case
\cite[Cor.~21]{ParkkonenPaulin2017}.

\subsection{A geometric reading: Basmajian at every depth}
The constant $c_k$ also comes out of Basmajian's identity, used at every level of nesting. This
is the three-dimensional analogue of the dynamical heuristic of \S3. In this subsection
$k\ne\Q(\sqrt{-3})$, so that the circles of $\mathcal S_k$ do not cross (Proposition~\ref{prop:embedded}).

Fix a point $z$ of $\pi$. The circles of $\mathcal S_k$ whose disks contain $z$ form a nested chain
$c_1(z)\supset c_2(z)\supset\cdots$. They are exactly the lifts of $F$ crossed by the geodesic ray
perpendicular to $\pi$ at $z$. Write $c_j(z)=g(\Rhat)$ with $g\in\Gamma$. Then $g^{-1}$ carries the
circles nested directly inside $c_j(z)$ to the outermost circles in a half-plane, whose disks
tile that half-plane up to measure zero (\S4.3). So the disks of the circles nested directly
inside $c_j(z)$ tile the disk of $c_j(z)$, and the circles of each depth together tile $F^+$
(Figure~\ref{fig:nest}). Hence the total area of the
disks with $1<n\le Y$ is $\area(F^+)$ times the average number of nesting levels with $1<n\le Y$.
(The circles with $n=1$ are the horodisks; only finitely many of them contain a given point.)

Now a typical geodesic in $M_k$ crosses $F$ at average rate $\area(F)/(2\vol(M_k))$, by the Crofton
formula. If the perpendicular rays are typical, then $\log n_j=\log n(c_j(z))$ grows at the rate
$2\vol(M_k)/\area(F)$, and the disks with $1<n\le Y$ have total area about
\[ \frac{\area(F^+)\area(F)}{2\vol(M_k)}\log Y. \]
On the other hand, by Theorem~A that area is
\[ \sum_{\substack{1<n\le Y\\ n\ \mathrm{admissible}}}H(N)\cdot2\pi\Bigl(\frac n{\sqrt{n^2-1}}-1\Bigr)\approx\sum_{\substack{1<n\le Y\\ n\ \mathrm{admissible}}}\frac{\pi H(N)}{n^2}, \]
and Corollary~\ref{cor:euler} makes it $2\pi c_k\log Y$. The two agree. The averaged statement follows
from Corollary~\ref{cor:euler}. The statement for almost every $z$ is still a conjecture:

\begin{conjecture}\label{conj:levy} Let $k\ne\Q(\sqrt{-3})$. For almost every $z\in\pi$,
\[ \lim_{j\to\infty}\frac1j\log n(c_j(z))=\frac{2\vol(M_k)}{\area(F)}. \]
\end{conjecture}

The right side is about $1.166$, $1.917$ and $1.698$ for $\Q(i)$, $\Q(\sqrt{-2})$ and
$\Q(\sqrt{-7})$. By self-similarity, the chains can be computed exactly. Reduce $z$ into the
fundamental domain of $\PSL(2,\Z)$, find the leopard spot $g(\Rhat)$ containing it, pull its
inside back to the upper half-plane by $g^{-1}$, and repeat. Figure~\ref{fig:levy} shows the
result for 1500 random points. The measured slopes lie $3$--$4\%$ below the predictions. We expect
this to be the bias from discarding the chains that enter spots too small to resolve, which
would have had large increments. The chains also show parabolic runs, where $n$ grows in
arithmetic progression, as in Figure~\ref{fig:nest}; these are the analogues of large partial
quotients. They are excursions of the perpendicular ray into a cusp of $M_k$. For a typical
geodesic of $M_k$ the depth of such excursions is governed by Sullivan's logarithm law
\cite{Sullivan1982}; the perpendicular rays from $F$ form a family of measure zero, so statements about typical
geodesics do not apply to them directly. This is also the difficulty in Conjecture~\ref{conj:levy}.

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/nest_Qsqrt2.pdf}
\caption{The nested chain around $z=0.42+0.38i$ for $k=\Q(\sqrt{-2})$, with $n=3,23,43,63,51489$.
Each disk panel shows the inside of $c_j$, rescaled; by self-similarity it is a M\"obius copy of
the leopard-spot packing. In each panel the bold circle is the next circle of the chain, labelled
by its value of $n$, and the dot is $z$. Panels 2--4 show a
parabolic run: $c_2,c_3,c_4$ are internally tangent at one point, and $n$ grows by $20$ each
time.}
\label{fig:nest}
\end{figure}

\begin{figure}[ht]
\centering\includegraphics[width=0.8\textwidth]{figures/levy.pdf}
\caption{Mean of $\log n_j$ against the nesting depth $j$, over 1500 random points of $F^+$ for
each field (chains resolved down to radius $1/1280$). Dashed: the slopes $2\vol(M_k)/\area(F)$ of
Conjecture~\ref{conj:levy}, drawn through the data at $j=8$.}
\label{fig:levy}
\end{figure}

\FloatBarrier
\section{Questions}

\begin{enumerate}
\item Basmajian's identity (Proposition~\ref{prop:basmajian}) runs over the outermost circles, a
thin set, while Theorem~A counts all circles. Each nesting level tiles $F^+$. Is there an
exact identity, rather than an asymptotic one, relating the two counts?
\item The Bridgeman--Kahn identity \cite{BridgemanKahn2010} for $M_k$ cut along $F$ expresses
$\vol(M_k)$, and so $\zeta_k(2)$, as a sum over the same orthospectrum, with correction terms from
the cusps. What are those corrections, and what does the identity say about
class numbers?
\item Let $Z(s)=\sum_nH(4(n^2-1)/|D|)\,n^{-s}$, over admissible $n$. Then $(s-2)Z(s)\to2c_k$ as
$s\to2^+$. The generating function of Hurwitz class numbers is Zagier's mock modular form of
weight $3/2$ \cite{Zagier1975}, so this series is a shifted convolution. Does $Z$ continue
meromorphically, and what are its poles?
\item Theorem~A is a statement about one arithmetic group acting on circles, and the proof is
the arithmetic of binary Hermitian forms. Arithmetic hyperbolic manifolds of simplest type
contain totally geodesic hyperplanes for every rational vector of positive norm, and their
orthospectra are representation numbers of quadratic forms. Is there an analogous formula in
every dimension, presumably an instance of Siegel's mass formula?
\item Prove Conjecture~\ref{conj:levy}, perhaps by effective equidistribution of the rays normal to
$F$, using the spectral gap of $M_k$.
\end{enumerate}

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}